%% file: psat-window.tex
\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark,needspace}
\hypersetup{pdftitle={Finite-depth posterior law and Bayes accuracy in the critical window of a planted 3-SAT tree},pdfauthor={Yan Ru Pei},pdfkeywords={planted 3-SAT, tree reconstruction, Kesten-Stigum threshold, critical window, Bayes accuracy, Gaussian variance mixture}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\Pois}{\operatorname{Pois}}
\newcommand{\BL}{\mathcal B}
\newcommand{\Cchi}{C_{\chi^2}}
\newcommand{\acc}{\operatorname{acc}}
\newcommand{\TV}{d_{\mathrm{TV}}}
\newcommand{\BP}{\mathrm{BP}}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\ptc}{p_{\mathrm{tc}}}
\newcommand{\win}{d_h(s)}
\newcommand{\MH}{M_h^{(s)}}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother

\title{Finite-depth posterior law and Bayes accuracy\\ in the critical window of a planted 3-SAT tree}
\author{Yan Ru Pei\\[0.3em]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{November 2026}

\begin{document}
\maketitle
\begin{abstract}
How accurately can one infer the root spin of a planted 3-SAT tree from the literal signs through depth \(h\) and the exact spins at that depth? We let every variable have a Poisson number of child clauses with mean \(d_h=d_*(1+s/h)\), where \(d_*\) is the Kesten--Stigum degree. If exact-leaf reconstruction fails at \(d_*\) and the quadratic coefficient \(c\) of the posterior second-moment recursion there is negative, then \(h\) times the posterior second moment converges to \(A(s)=s/(|c|(1-e^{-s}))\), with \(A(0)=1/|c|\). The root posterior mean multiplied by \(\sqrt h\) converges to \(\sqrt{A(s)W}\,G\), where \(G\) is standard normal and \(W\) is the independent Galton--Watson martingale limit of the tree at degree \(d_*\). The convergence holds jointly with each fixed initial portion of the tree, uniformly for \(s\) in compact sets. Thus \(\sqrt h\) times the optimal accuracy advantage over random guessing converges to \(\sqrt{A(s)/(2\pi)}\,\E\sqrt W\). We also obtain the limiting fourth moment and a Gaussian approximation conditional on the full unmarked tree. The conditional variance is estimated by the normalized population at generation \(L\), taking \(h\) to infinity before \(L\). The proof sums a reciprocal moment recursion and compares the posterior on a fixed initial block to a weighted sum of independent boundary messages. The hypotheses hold for the clause-distribution-control plantings with all-true pattern probability \(0\le p_0\le0.0321\).
\end{abstract}

\input{sec1-intro}
\input{sec2-moments}
\input{sec3-block}
\input{sec4-mixture}
\input{sec5-tree-conditional}
\clearpage

\input{biblio}
\end{document}

%% file: sec1-intro.tex
\section{Introduction}\label{sec:intro}

Consider a rooted tree in which every variable has an independent \(\Pois(d)\) number of child clauses, and every clause has two child variables. The tree is independent of the spins, which take values in \(\{-1,+1\}\) and are independent and uniform. Each clause independently samples a truth pattern \(t\in\{-1,+1\}^3\) from a law \(Q\). Its three literal signs \(q\) are the coordinatewise products of \(t\) and the spins of its parent and two children. The observer sees the tree and all literal signs down to depth \(h\), together with the spins at precisely depth \(h\), where each generation crosses one clause. We ask how the best accuracy of guessing the root behaves when \(d\) is within order \(1/h\) of the Kesten--Stigum degree.

We use the clause-distribution-control family of Barthel et al.\ \cite[p.~2]{Barthel}. Each individual pattern with \(0,1,2,3\) false literals has respective probability \(p_0,(1-4p_0)/6,(1+2p_0)/6,0\), with \(p_0\in[0,1/4)\) fixed. In particular every planted clause is satisfied, and any single coordinate of a truth pattern is uniform. The pair and triple correlations of the truth pattern are
\begin{equation}\label{eq:parameters}
\lambda=\frac{4p_0-1}{3},\qquad
\gamma=4p_0,\qquad
a=\frac{\gamma^2-2\lambda^3}{2\lambda^2},\qquad c=a-1 .
\end{equation}
A small posterior message propagates along a single path with a factor of magnitude \(|\lambda|\) per generation. Since the mean number of child variables is \(2d\), the linear factor for the posterior second moment is \(\kappa=2d\lambda^2\). It equals one at the Kesten--Stigum degree \(d_*=(2\lambda^2)^{-1}\).

Write \(\E_d\) for expectation in the depth experiment at degree \(d\), \(T_j\) for its unmarked tree through generation \(j\), and \(Z_j(T_j)\) for the number of variables at generation \(j\). The root posterior mean \(M_j\) is the expectation of the root spin given the full depth-\(j\) data just specified. We assume
\begin{equation}\label{eq:hypotheses}
c<0,\qquad \lim_{j\to\infty}\E_{d_*}[M_j^2]=0 .
\end{equation}
The second condition is non-reconstruction from exact leaves at \(d_*\). The first is equivalent to \(p_0<\ptc=(7-3\sqrt5)/4\). For \(h\ge1\) and \(1+s/h>0\), give \emph{every} variable in the depth-\(h\) experiment the same clause mean \(\win=d_*(1+s/h)\), including those near the boundary. In this experiment let \(\MH\) denote \(M_h\), and use \(\E\) for its expectation when the parameters are understood. Define
\begin{equation}\label{eq:A}
A(s)=\left(|c|\int_0^1 e^{-st}\,dt\right)^{-1}
     =\frac{1}{|c|}\frac{s}{1-e^{-s}}\quad(s\ne0),\qquad A(0)=\frac1{|c|}.
\end{equation}
Let \(T^*\) be the infinite Galton--Watson hypertree at \(d_*\), allowing extinction. Its variable offspring law is \(2\Pois(d_*)\), with mean \(b=2d_*=\lambda^{-2}\). Put \(W=\lim_{L\to\infty} b^{-L}Z_L(T^*)\). The symbol \(G\) denotes a standard normal independent of \(T^*\). Let \(\BL\) be the real test functions on \(\R\) of supremum norm and Lipschitz constant at most one. All tree and data laws below are unconditioned on survival.

\begin{theorem}[Second moment and posterior law]\label{thm:annealed}
Under \eqref{eq:hypotheses}, for each \(S>0\) there are \(C,h_0<\infty\), depending on \(p_0,S\), such that for \(h\ge h_0\)
\begin{equation}\label{eq:scalar-result}
\sup_{|s|\le S}\left|\frac{1}{h\,\E[(\MH)^2]}-|c|\int_0^1e^{-st}\,dt\right|
\le C\frac{1+\log h}{h}.
\end{equation}
In particular \(h\,\E[(\MH)^2]\to A(s)\) uniformly on \([-S,S]\). For each fixed \(L_0\ge0\),
\begin{equation}\label{eq:joint-result}
\lim_{h\to\infty}\sup_{|s|\le S}\sup_{\substack{|g|\le1\\ f\in\BL}}
\left|\E\big[g(T_{L_0})f(\sqrt h\,\MH)\big]
-\E\big[g(T^*_{L_0})f(\sqrt{A(s)W}\,G)\big]\right|=0,
\end{equation}
where \(g\) is a function of the first \(L_0\) generations of the unmarked tree.
\end{theorem}

Given the observations, the most likely root spin has posterior probability \((1+|M_h|)/2\). The corresponding Bayes accuracy averaged over all the observations is \(\acc_h(s)=1/2+\E|\MH|/2\). Throughout, \(\TV(\mu,\nu)=\sup_B|\mu(B)-\nu(B)|\), where \(B\) ranges over measurable events. For the two data laws given root spins \(+1\) and \(-1\), this distance is \(\E|M_h|\), so the accuracy advantage above is one half of their total variation distance.

\begin{corollary}[Accuracy and fourth moment]\label{cor:annealed}
Under \eqref{eq:hypotheses}, uniformly for \(s\) on compact sets,
\begin{align}
\sqrt h\,(\acc_h(s)-1/2)&\longrightarrow \sqrt{\frac{A(s)}{2\pi}}\,\E\sqrt W,\label{eq:accuracy-result}\\
h^2\,\E[(\MH)^4] &\longrightarrow K_* A(s)^2,\quad
K_*:=3\,\E[W^2]=\frac{3(1+\lambda^2)}{1-\lambda^2}.\label{eq:fourth-result}
\end{align}
\end{corollary}

The tree in the experiment also predicts how much information that experiment carries. Write \(W_L(T_h)=\lambda^{2L}Z_L(T_h)\) for \(L\le h\), \(X_h(T_h)=\E[(\MH)^2\mid T_h]\), and \(\gamma_f(v)=\E f(\sqrt v\,G)\) for \(v\ge0\). Conditioning on \(T_h\) fixes only the unmarked tree. The experiment still averages over the clause signs and exact boundary spins.

\Needspace{11\baselineskip}
\begin{theorem}[Tree-conditional second moment and posterior law]\label{thm:conditional}
Under \eqref{eq:hypotheses}, write \(A_S=\sup_{|s|\le S}A(s)\) for \(S>0\). For every fixed \(L\ge1\),
\begin{equation}\label{eq:conditional-second}
\limsup_{h\to\infty}\sup_{|s|\le S}
\E\left[\left|hX_h(T_h)-A(s) W_L(T_h)\right|^2\right]
\le A_S^2\,\frac{2}{b-1}\lambda^{2L}.
\end{equation}
For every \(f\in\BL\),
\begin{equation}\label{eq:conditional-law}
\lim_{L\to\infty}\limsup_{h\to\infty}\sup_{|s|\le S}
\E\left|\E[f(\sqrt h\,\MH)\mid T_h]-\gamma_f(A(s)W_L(T_h))\right|=0 .
\end{equation}
The tree-conditional accuracy \(\acc_h(T_h)=1/2+\E[|\MH|\mid T_h]/2\) satisfies
\begin{equation}\label{eq:conditional-acc}
\lim_{L\to\infty}\limsup_{h\to\infty}\sup_{|s|\le S}
\E\left|\sqrt h\,(\acc_h(T_h)-1/2)-\sqrt{\frac{A(s)W_L(T_h)}{2\pi}}\right|=0 .
\end{equation}
\end{theorem}

Theorems \ref{thm:annealed} and \ref{thm:conditional} apply to the entire interval \(0\le p_0\le0.0321\). The needed non-reconstruction result was proved in \cite[Theorem~4.2 and Corollary~6.6]{PeiKS}. Its argument is analytic for \(0\le p_0\le p_t\), where \(p_t\) is the root of \(27p=(1-4p)^2(1-p)\) in \([0,1/4]\). The extension to \(p_t<p_0\le0.0321\) uses exact interval certificates from that work. The moment recursion and the posterior limit arguments here are analytic throughout the range of \eqref{eq:hypotheses}. For example, \(p_0=1/100<p_t\) gives \(A(0)=3200/2151\) and \(K_*=689/187\), with an explicit two-sided bound on \(\E\sqrt W\) in Section~\ref{sec:mixture}.

\paragraph{Relation to earlier results.}
The threshold and the sign of the quadratic coefficient come from the preceding analysis of this same planting \cite[Proposition~1.4 and Sections~3, 5 and~6]{PeiKS}. That work provides a one-sided depth bound after entry into the small-message regime, with numerical evidence for the critical \(1/h\) behavior \cite[Sections~6.2 and~9]{PeiKS}. Gu's threshold theorem for a flip-symmetric three-uniform Poisson broadcast and its channel comparisons \cite[Theorem~1 and Section~5.2]{Gu} precede the threshold analysis for the marked clause laws used here. The use of a fourth-moment estimate to close a second-moment recursion follows the critical moment method of Gu and Pandey \cite[Theorem~7 and Lemmas~12--14]{GuPandey}. Formal fixed-point expansions for flip-symmetric interactions appear in \cite[Section~V.3]{RSZ}. On regular pairwise trees, Jain et al.\ \cite[Corollary~4 and Section~3]{Jain} give a Gaussian approximation for the normalized limiting posterior, and Gu, Roozbehani and Polyanskiy \cite[Sections~III and~IV, arXiv version]{GRP} bound near-critical information and guessing error. Those pairwise works take the infinite-depth limit before approaching the threshold. In our experiment the distance to threshold and the available depth scale together, and the fluctuations of the tree enter the leading law through \(W\).

\paragraph{Proof.}
After a fixed entry depth, the fourth moment is bounded by a constant times the square of the second moment. Then the second-moment update can be expanded to quadratic order with a cubic remainder. Reciprocating the update gives an affine recursion whose geometric weights approach \(e^{-st}\), yielding \eqref{eq:A}. For the distribution, cut the tree at generation \(L\). The data on the initial block have an exact density with respect to uniform clause signs and independent, symmetric messages at the cut. The linear term in the posterior is a signed sum of those messages with weights of magnitude \(|\lambda|^L\). For fixed \(L\) the density tilt has a vanishing effect on the law, and the nonlinear error vanishes after multiplication by \(\sqrt h\). Averaging the error of Gaussian replacement then lets \(L\) tend to infinity. The sum of squared weights is \(W_L\), which explains the random variance. With the whole tree fixed the boundary messages can have different variances. A second-moment estimate over the random subtree shapes shows that the sum of these variances is approximated by \(A(s)W_L(T_h)\).

%% file: sec2-moments.tex
\section{The second-moment recursion}\label{sec:moments}

We first obtain a two-sided scalar recursion throughout the \(1/h\) window. The challenge is that a small second moment alone does not control its quadratic term. We use the fourth moment to bound the remainder and show that this bound holds at all depths beyond a fixed entry time.

\subsection{One-clause and variable updates}

A channel with input \(\{-1,+1\}\) is binary memoryless symmetric (BMS) if an involution of its output swaps the two input laws. Under a uniform input, the posterior mean of a BMS channel is symmetric about zero. We call its absolute value the reliability \(\theta\), and its second moment \(\Cchi(P)=\E[\theta^2]\) the \(\chi^2\)-capacity of the channel \(P\).

The truth-pattern law has the expansion
\begin{equation}\label{eq:fourier}
8Q(t)=1+\lambda(t_1t_2+t_1t_3+t_2t_3)+\gamma t_1t_2t_3.
\end{equation}
For a clause \(e\) with parent \(u\) and children \(v,w\), the conditional probability of its marks and child spins is \(\tfrac14Q(q_u^e x_u,q_v^e x_v,q_w^e x_w)\). In particular, flipping the root spin and its marks at all incident clauses preserves likelihood, giving a BMS channel for each fixed unmarked shape, with exact revelation as the BMS channel at depth zero. The reduction in \cite[Lemma~3.1]{PeiKS} rewrites the contribution of a clause using the two child BMS channels. Apply their output involutions when the respective child mark is \(-1\). In the likelihood sum, change variables from child spins to child truth values. The two child marks are then independent fair signs and can be dropped. The parent mark is retained, making the clause channel BMS. Independent clauses give conditionally independent outputs given the root spin. We denote the operation of combining such outputs by \(\star\). With \(\Pois(d)\) clauses, revealing their count gives a mixture of these products, denoted \(\BP_d(P)\) when the child channels are both \(P\).

Put \(x_j(d)=\E_d[M_j^2]\), \(y_j(d)=\E_d[M_j^4]\). They are the second and fourth moments of the channel \(\BP_d^j(\Id)\), with \(\Id\) the exact-spin channel. For a generic BMS input \(P\), write \(x,y\) for its second and fourth moments, \(x',y'\) for the clause output moments, and \(x_{\mathrm{out}},y_{\mathrm{out}}\) for the moments of \(\BP_d(P)\). In particular \(0\le y\le x\le1\). We use the following bounds from \cite[Equation~(3.4) and Lemma~5.1]{PeiKS}, valid at general \(d>0\):
\begin{align}
\psi(x)\le x'&\le\psi(x)+2C_xxy,
& y'&\le\lambda^4(2y+6x^2)+2C_Dxy,\label{eq:clause-bounds}\\
|x_{\mathrm{out}}-dx'+d^2(x')^2|&\le\tfrac23 d^3(x')^3+m_5(d)x'y',
& y_{\mathrm{out}}&\le dy'+3d^2(x')^2.\label{eq:variable-bounds}
\end{align}
Here \(\kappa'=\gamma^2-2\lambda^3\), \(\psi(x)=2\lambda^2x+\kappa'x^2\),
\(C_x=\lambda^2(\lambda^2+\kappa'/2)/(1-\lambda^2)\), \(C_D\) is the finite constant from \cite[Lemma~3.4]{PeiKS}, and \(m_5(d)=\E[N_d^5]\) for \(N_d\sim\Pois(d)\). The fourth-moment inequality in \eqref{eq:variable-bounds} follows by Poisson averaging the bound in Lemma~5.1(a) of that work. By \cite[Remark~6.5]{PeiKS}, \(x'\) is uniformly less than \(1/2\) when \(p_0\le\ptc\). In this case \cite[Lemma~5.1(c)]{PeiKS} also gives
\[
x_{\mathrm{out}}\ge \tfrac12(1-e^{-2dx'})
\ge \tfrac12(1-e^{-2\kappa x})\ge\kappa x-\kappa^2x^2 ,
\]
using \(dx'\ge d\psi(x)\ge\kappa x\). Thus \(x_j(d)>0\) for all \(d>0,j\ge0\), starting from \(x_0=1\). With \(b'=C_x/\lambda^2\), the same bounds and \(y\le x\) yield
\begin{align}
y_{\mathrm{out}} &\le \mu_\kappa(x)y+B_\kappa(x)x^2,\label{eq:fourth-rec}\\
\mu_\kappa(x)&=\kappa\left(\lambda^2+\frac{C_D}{\lambda^2}x\right),
& B_\kappa(x)&=3\kappa\lambda^2+3\kappa^2\bigl(1+(a+b')x\bigr)^2.\notag
\end{align}
Indeed \(dx'\le\kappa x(1+ax+b'y)\), and \(dy'\le\mu_\kappa(x)y+3\kappa\lambda^2x^2\).

\subsection{Uniform entry and control of the fourth moment}

The function \(j\mapsto x_j(d)\) is nonincreasing: starting with the exact depth-\(j\) spins, the depth-\((j+1)\) data can be generated by fresh randomness. Conditional Jensen's inequality then gives the comparison of capacities. Also \(d\mapsto x_j(d)\) is nondecreasing by Poisson thinning, which discards branches independently of the spins and reduces the experiment to the smaller degree \cite[Lemma~3.2]{PeiKS}.

For fixed \(j\), the law of \(T_j\) is continuous in total variation in \(d>0\). On the countable set of ordered tree shapes its probability mass at a given shape is
\[
\prod_{u:\,\operatorname{depth}(u)<j}e^{-d}d^{n_u}/n_u!,
\]
where \(n_u\) is the number of child clauses of variable \(u\) in that shape. Each mass is continuous, and pointwise convergence of probability masses implies convergence in total variation. Conditional on \(T_j\), the labels and hence the posterior have a law independent of \(d\), so \(x_j(d)\) is continuous as well. For every \(\varepsilon>0\), the non-reconstruction hypothesis yields \(j_0\) with \(x_{j_0}(d_*)<\varepsilon/2\). Continuity gives \(\delta\in(0,1/10]\) with \(x_{j_0}((1+\delta)d_*)\le\varepsilon\). Applying both monotonicities shows that \(x_j(d)\le\varepsilon\) for \(j\ge j_0\) and \(d\le(1+\delta)d_*\).

Let \(r_j=y_j/x_j^2\), at the degree currently in use. If \(x_j\) is small enough that \(1-\kappa x_j>0\), the preceding inequalities give
\begin{equation}\label{eq:ratio-rec}
r_{j+1}\le\frac{\mu_\kappa(x_j)r_j+B_\kappa(x_j)}{\kappa^2(1-\kappa x_j)^2}.
\end{equation}
At \(x=0\) the coefficient of \(r_j\) on the right is \(\lambda^2/\kappa\). Since \(\lambda^2\le1/9\), this coefficient is uniformly less than \(1/2\) for \(\kappa\in[9/10,11/10]\). By continuity we can choose \(\varepsilon_1>0\) and \(B_1<\infty\) so that for \(0\le x_j\le\varepsilon_1\) and \(\kappa\) in that interval, \eqref{eq:ratio-rec} is bounded above by \(r_j/2+B_1\). For \(\varepsilon\le\varepsilon_1\) take \(j_0,\delta\) as above. At entry,
\[
r_{j_0}(d)\le 1/x_{j_0}(d)\le 1/x_{j_0}((1-\delta)d_*)<\infty
\]
for \(d\in[(1-\delta)d_*,(1+\delta)d_*]\). The affine bound then gives \(y_j(d)\le\Gamma x_j(d)^2\) for all \(j\ge j_1\) and degrees in this interval, where \(\Gamma=1+2B_1\) and \(j_1\ge j_0\) is fixed. In particular \(\Gamma\) depends only on \(p_0\) and is chosen before taking \(\varepsilon\) smaller.

\subsection{Summing the reciprocal recursion}

When \(y\le\Gamma x^2\), \eqref{eq:clause-bounds} gives \(x'=\psi(x)+O(x^3)=O(x)\) and \(y'=O(x^2)\). Inserting these estimates in \eqref{eq:variable-bounds}, which holds uniformly for bounded \(d\), gives \(x_{\mathrm{out}}=d\psi(x)-d^2\psi(x)^2+O(x^3)\). Expanding yields the required two-sided estimate
\begin{equation}\label{eq:scalar-expansion}
x_{\mathrm{out}}=\kappa x+\kappa(a-\kappa)x^2+O(x^3),
\qquad \kappa\in[9/10,11/10],
\end{equation}
where the remainder is bounded by a constant depending only on \(p_0,\Gamma\) times \(x^3\). Factoring out \(\kappa x\) leaves \(1+\xi\) with \(\xi=(a-\kappa)x+O(x^2)\). For positive \(x\) sufficiently small, \(|\xi|\le1/2\). Using \((1+\xi)^{-1}=1-\xi+\xi^2/(1+\xi)\) gives
\begin{equation}\label{eq:inverse}
\frac{1}{x_{\mathrm{out}}}=\frac{1}{\kappa x}+\frac{\kappa-a}{\kappa}+O(x).
\end{equation}
This inversion is uniform in the same parameter interval. We now choose \(\varepsilon\le\varepsilon_1\) small enough for \eqref{eq:inverse} and for its error to be at most \(|c|/8\) when \(x\le\varepsilon\). Choose the entry parameters \(j_0,\delta,j_1\) for this \(\varepsilon\), reducing \(\delta\) if needed so that \(\delta\le |c|/4\). This order of choices keeps all entry parameters independent of the final depth \(h\).

Fix \(S>0\), take \(h\) sufficiently large, and set \(d=d_h(s)\), \(\kappa=1+s/h\), \(x_j=x_j(d)\), \(u_j=1/x_j\) for \(|s|\le S\). Then \(\kappa\in[1-\delta,1+\delta]\) and \(h\ge2S\). For \(j_1\le j<h\), \eqref{eq:inverse} reads
\[
u_{j+1}=\kappa^{-1}u_j+(\kappa-a)/\kappa+e_j,\qquad |e_j|\le C_0x_j.
\]
Since \(\kappa-a\ge 3|c|/4\), the last two terms are at least \(|c|/2\) in sum. For \(0\le m\le h\), \(e^{-S}\le\kappa^{-m}\le e^{2S}\). Iterating the lower bound gives
\begin{equation}\label{eq:decay}
x_{j_1+n}\le 2e^S/(|c|n),\qquad 1\le n\le h-j_1.
\end{equation}
Iterating the full expression gives
\begin{equation}\label{eq:inverse-summed}
u_h=\kappa^{-(h-j_1)}u_{j_1}
 +\frac{\kappa-a}{\kappa}\sum_{m=0}^{h-j_1-1}\kappa^{-m}
 +\sum_{j=j_1}^{h-1}\kappa^{-(h-1-j)}e_j.
\end{equation}
The first term is at most \(e^{2S}/x_{j_1}((1-\delta)d_*)\). The last is \(O_{p_0,S}(1+\log h)\) by \eqref{eq:decay}. Uniformly for \(|s|\le S\) and \(m\le h\), \(\kappa^{-m}=e^{-ms/h}(1+O_S(h^{-1}))\). The sum of \(e^{-ms/h}\) over the displayed range, divided by \(h\), differs from \(\int_0^1 e^{-st}\,dt\) by \(O_{S,j_1}(h^{-1})\). The integrand is uniformly Lipschitz, and the sum omits only \(j_1\) mesh points. Finally \((\kappa-a)/\kappa=|c|+O_{p_0,S}(h^{-1})\). This proves \eqref{eq:scalar-result}. The integral is bounded away from zero on compact \(s\)-sets, so inversion also gives the same error order for \(h x_h-A(s)\). The constants depend on the entry depth supplied by qualitative non-reconstruction.

Two consequences will be used below. For any fixed \(L\), setting \(s'=s(h-L)/h\) gives \(d_{h-L}(s')=d_h(s)\). Applying \eqref{eq:scalar-result} at depth \(h-L\) and using continuity of \(A\) on \([-S,S]\) yields
\begin{equation}\label{eq:shift-depth}
\sup_{|s|\le S}\bigl|h x_{h-L}(d_h(s))-A(s)\bigr|\longrightarrow0,\qquad
y_{h-L}(d_h(s))\le\Gamma x_{h-L}(d_h(s))^2
\end{equation}
for the inequality at all sufficiently large \(h\). Also
\begin{equation}\label{eq:kurt-upper}
\limsup_{h\to\infty}\sup_{|s|\le S}\frac{y_h(d_h(s))}{x_h(d_h(s))^2}\le K_*.
\end{equation}
To see this, the two coefficients on the right of \eqref{eq:ratio-rec} tend to \(\lambda^2\) and \(3(1+\lambda^2)\) as \(\kappa\to1\) and \(x_j\to0\). For any small \(\eta>0\) and all sufficiently large \(h\), \eqref{eq:decay} bounds them by \(\lambda^2+\eta<1\) and \(3(1+\lambda^2)+\eta\) from a fixed depth \(J\ge j_1\) onward, uniformly in \(s\). Iterate from \(r_J\le\Gamma\), let \(h\to\infty\), and then let \(\eta\downarrow0\). The limiting upper bound is \(3(1+\lambda^2)/(1-\lambda^2)\).

%% file: sec3-block.tex
\section{A product reference law on a fixed block}\label{sec:block}

Cut the experiment at generation \(L<h\), and fix the initial tree \(t=T_L\). Write \(V(t)\) and \(E(t)\) for its variable and clause sets, \(o\) for its root, and \(\partial t\) for its \(Z=|\partial t|\) variables at generation \(L\). The data consist of the marks \(q\) in the initial block and the data \(D_v\) from the depth-\((h-L)\) experiment below each \(v\in\partial t\). We allow a different BMS channel \(N_v(\cdot\mid x_v)\) for each boundary variable. This covers both averaging over the subtrees and fixing their shapes. Set
\[
N_{v,0}(D)=\tfrac12\bigl(N_v(D\mid+1)+N_v(D\mid-1)\bigr),\qquad
N_v(D\mid x)=N_{v,0}(D)(1+x\,m_v(D)),
\]
where \(m_v(D)\) is the posterior mean at \(v\) from its data alone under a uniform prior. Under \(N_{v,0}\), \(m_v\) has a symmetric law. Define \(\PP_t^0\) to be the law under which all the marks \(q\) are uniform and independent and the \(D_v\) are independent with laws \(N_{v,0}\), independent also of \(q\).

For \(x\in\{-1,+1\}^{V(t)}\), write \(x^e\) for its three spins on \(e\), \(\odot\) for coordinatewise product, and let \(\E_x\) average independent uniform spins. Define
\begin{align*}
w_{t,q}(x)&=\prod_{e\in E(t)}8Q(q^e\odot x^e),\\
\Psi_t(q,\mu)&=\E_x\left[w_{t,q}(x)\prod_{v\in\partial t}(1+x_v\mu_v)\right],\\
\Phi_t(q,\mu)&=\E_x\left[x_o\,w_{t,q}(x)\prod_{v\in\partial t}(1+x_v\mu_v)\right],\qquad
F_t(q,\mu)=\frac{\Phi_t(q,\mu)}{\Psi_t(q,\mu)} .
\end{align*}
Set \(F_t=0\) at zeros of the density. Since the truth-pattern likelihood per clause conditional on the parent spin is \(\tfrac14Q(q^e\odot x^e)\) for its child spins and marks together, averaging over the root spin and summing the other spins gives
\[
\PP\bigl(q,(D_v)_v\mid t\bigr)
 =8^{-|E(t)|}\left(\prod_v N_{v,0}(D_v)\right)\Psi_t(q,m).
\]
The factor \(8^{-|E(t)|}\) follows from \(|V(t)|=1+2|E(t)|\). Inserting \(x_o\) in the same sum gives the posterior numerator. Thus \(\Psi_t(q,m)\) is the density relative to \(\PP_t^0\) and the root posterior is \(F_t(q,m)\). The identity holds with all subtree shapes fixed, since conditional on each shape its labels are still distributed by \(N_v\).

\begin{lemma}[The linear boundary term]\label{lem:linear}
For any fixed \(t,q\) the polynomials \(\Psi_t,\Phi_t\) in \(\mu\) are affine in each coordinate separately, with coefficients of absolute value at most one. Also
\[
\Psi_t(q,0)=1,\qquad \Phi_t(q,0)=0,\qquad
\partial_{\mu_v}\Phi_t(q,0)=\lambda^L\sigma_v(q),
\]
where \(\sigma_v(q)\) is the product of the parent and path-child marks in each clause of the root-to-\(v\) path. For \(\tau=\sum_v|\mu_v|\le1/2\),
\[
\left|F_t(q,\mu)-\lambda^L\sum_v \sigma_v(q)\mu_v\right|\le 5\tau^2.
\]
For all \(\mu\in[-1,1]^{\partial t}\), \(|\Psi_t(q,\mu)-1|\le\prod_v(1+|\mu_v|)-1\).
\end{lemma}

\begin{proof}
Integrate out the children of a terminal clause \(e\) first. The factor \(8Q(q^e\odot x^e)\) averages to 1 for either parent spin, because each truth coordinate is uniform. Repeating up the tree gives \(\E_xw_{t,q}=1\). The coefficients of both polynomials are averages under this probability density of products of spins, so their absolute values are at most one. Also \(\Psi_t\) lies between \(\prod_v(1-|\mu_v|)\) and \(\prod_v(1+|\mu_v|)\). The sum of these two products is at least 2, since the odd terms cancel and the even terms are nonnegative. This proves the bound on the density difference.

For the constant term of \(\Phi_t\), remove every clause by the same averaging, leaving \(\E_x x_o=0\). For the coefficient of \(\mu_v\), the spin factor is \(x_ox_v\). Integrate away all branches off the path from \(o=u_0\) to \(v=u_L\). In the \(k\)th path clause, average over the other child spin to obtain, by \eqref{eq:fourier}, \(1+\lambda q_{u_{k-1}}^{e_k}q_{u_k}^{e_k}x_{u_{k-1}}x_{u_k}\). When these factors are expanded and averaged against \(x_ox_v\), only the product of all \(L\) edge terms has every spin to an even power. Its coefficient is \(\lambda^L\sigma_v(q)\).

Put \(\ell=\lambda^L\sum_v\sigma_v(q)\mu_v\). Then \(|\ell|\le\tau\), and the coefficient bounds give
\[
|\Phi_t-\ell|\le e^\tau-1-\tau\le \tfrac12 e^\tau\tau^2,\qquad
|\Psi_t-1|\le e^\tau-1\le e^\tau\tau.
\]
For \(\tau\le1/2\), the lower bound on the density gives \(\Psi_t\ge1-\tau\ge1/2\). Consequently
\[
|F_t-\ell|\le \frac{|\Phi_t-\ell|+|\ell||\Psi_t-1|}{\Psi_t}
\le 3e^{1/2}\tau^2\le5\tau^2.\qedhere
\]
\end{proof}

\begin{lemma}[Fixed-block comparison]\label{lem:compare}
Let \((\xi_v)_v\) be independent with the respective reference laws of the scores \(m_v\), and let \(x_v^{\flat}=\E[\xi_v^2]\). For \(\omega>0\) and \(f\in\BL\),
\begin{multline}\label{eq:compare}
\left|\E[f(\omega M_h)\mid t]-\E f\left(\omega\lambda^L\sum_{v\in\partial t}\xi_v\right)\right|\\
\le \min\left(2,\ \prod_{v\in\partial t}(1+\sqrt{x_v^{\flat}})-1
 +(8+5\omega)\,Z\sum_{v\in\partial t}x_v^{\flat}\right).
\end{multline}
If the \(N_v\) are fixed by conditioning on all subtree shapes, the conditional expectation on the left fixes those shapes as well as \(t\).
\end{lemma}

\begin{proof}
Under the product reference law the expected absolute density difference is at most \(\prod_v(1+\E_0|m_v|)-1\) by Lemma~\ref{lem:linear} and independence. Changing measure in the expectation of the bounded test costs at most this amount. Under the reference law, with \(\tau=\sum_v|m_v|\), replacing \(F_t\) by its linear term costs at most
\[
2\PP_t^0(\tau>1/2)+5\omega\,\E_0[\tau^2]\le (8+5\omega)\,Z\sum_v x_v^{\flat}.
\]
Here we used Markov's inequality and \(\tau^2\le Z\sum_v m_v^2\). Conditional on \(q\) under the reference law, the signs \(\sigma_v(q)\) can be absorbed into the independent symmetric scores. The resulting sum has the displayed law. The entire difference is at most 2 since \(f\) is bounded by one.
\end{proof}

If \(Z=0\), the density is one and the posterior is zero. Thus extinction before the observed generation is included in the comparison.

\subsection{Gaussian replacement and smoothing}

For independent symmetric \(\xi_v\) with finite fourth moments, write \(x_v^{\flat}=\E[\xi_v^2]\) and \(y_v^{\flat}=\E[\xi_v^4]\). Replacing them one at a time by independent \(N(0,x_v^{\flat})\) variables gives, for \(f\in C_b^4(\R)\) and \(\omega\in\R\),
\begin{equation}\label{eq:replacement}
\left|\E f\left(\omega\sum_v\xi_v\right)
       -\gamma_f\left(\omega^2\sum_v x_v^{\flat}\right)\right|
\le \frac{\omega^4\|f^{(4)}\|_\infty}{24}
   \sum_v\bigl(y_v^{\flat}+3(x_v^{\flat})^2\bigr).
\end{equation}
Indeed, expand around the sum of all the other terms to order three. The first three moments of the increment agree, by symmetry and matching variance. The fourth-order remainders are bounded by the right side one variable at a time. This estimate needs neither a positive lower bound on the variances nor identical laws.

For \(K<\infty\) let \(\mathcal F_K=\{f\in\BL\cap C_b^4(\R):\|f^{(4)}\|_\infty\le K\}\). If \(f\in\BL\), convolution with the \(N(0,\eta^2)\) density \(\phi_\eta\) gives \(f_\eta\in\mathcal F_{\sqrt6\,\eta^{-3}}\) and \(\|f-f_\eta\|_\infty\le\eta\). The convolution preserves the supremum norm and Lipschitz bounds, and the weak first derivative of \(f\) has absolute value at most 1. Hence the bound on the fourth derivative follows from
\(\|\phi_\eta^{(3)}\|_1=\eta^{-3}\E|G^3-3G|\le\sqrt6\,\eta^{-3}\). For all \(f\in\BL\) we will also use
\begin{equation}\label{eq:gaussian-cont}
|\gamma_f(v)-\gamma_f(v')|
\le|\sqrt v-\sqrt{v'}|\le\sqrt{|v-v'|}\qquad(v,v'\ge0),
\end{equation}
by coupling both Gaussians with the same \(G\) and using \(\E|G|\le1\).

%% file: sec4-mixture.tex
\section{The variance mixture and Bayes accuracy}\label{sec:mixture}

\subsection{The normalized tree population}

At degree \(d_*\), put \(W_L=W_L(T^*)=b^{-L}Z_L(T^*)\). The offspring variance is \(2b\). The population increments give a martingale with \(\E W_L=1\) and, conditional on generation \(L\), the variance of \(W_{L+1}-W_L\) is \(2b\,Z_L/b^{2L+2}\). Therefore
\[
\E[(W_{L+1}-W_L)^2]=2b^{-L-1}.
\]
These increments are orthogonal in \(L^2\). Their squared norms sum to \(2/(b-1)\), so the \(L^2\) martingale convergence theorem gives a limit \(W\), both almost surely and in \(L^2\), with
\begin{equation}\label{eq:population}
\E W=1,\qquad \E[W^2]=1+\frac{2}{b-1}=\frac{1+\lambda^2}{1-\lambda^2},
\qquad \E[(W-W_L)^2]=\frac{2}{b-1}b^{-L}.
\end{equation}

Extinction implies \(W=0\). By the branching property, \(W\) has the law of \(b^{-1}\sum_{i=1}^{D}W^{(i)}\), where \(D\sim 2\Pois(d_*)\) is independent of the i.i.d. copies \(W^{(i)}\). Since \(W\ge0\), \(\PP(W=0)\) is a fixed point of the generating function \(r\mapsto e^{d_*(r^2-1)}\). It is less than 1 because \(\E W=1\). The generating function is strictly convex, takes the value 1 at 1, and has derivative \(b>1\) there, so there is exactly one fixed point in \([0,1)\). This fixed point is the extinction probability, obtained by iterating the generating function from 0. Thus \(W=0\) exactly on extinction, up to null events. In particular \(\PP(W=0)\ge\PP(Z_1=0)=e^{-d_*}\).

\subsection{Proof of the posterior-law limit}

Fix \(S>0\), \(K<\infty\) and \(L\ge\max(1,L_0)\), and consider \(f\in\mathcal F_K\) as defined in Section~\ref{sec:block}. First fix a tree shape \(t=T_L\) and set \(x=x_{h-L}(d_h(s))\), \(y=y_{h-L}(d_h(s))\), \(Z=Z_L(t)\), and \(W_L(t)=\lambda^{2L}Z\). Given \(t\), the independent reference scores have identical second and fourth moments \(x,y\). Lemma~\ref{lem:compare} and \eqref{eq:replacement} approximate the expectation of \(f(\sqrt h\,\MH)\) by \(\gamma_f(hxW_L(t))\). By \eqref{eq:gaussian-cont}, the total difference from \(\gamma_f(A(s)W_L(t))\) is at most
\begin{multline}\label{eq:one-tree-error}
(1+\sqrt x)^Z-1+(8+5\sqrt h)Z^2x\\
 +\frac{K(\Gamma+3)}{24}\lambda^{2L}W_L(t)(hx)^2
 +\sqrt{W_L(t)|hx-A(s)|}.
\end{multline}
Indeed, the Gaussian replacement term is \(K h^2\lambda^{4L}Z(y+3x^2)/24\). At this fixed \(L,t\), \eqref{eq:shift-depth} implies that \(hx\to A(s)\) and \(x=O_{p_0,S,L}(h^{-1})\) uniformly on the compact set. The first, second and fourth terms in \eqref{eq:one-tree-error} therefore tend to zero. Denote the difference by \(e_t(h,s,f)\). Since \(e_t\le2\), we have
\begin{equation}\label{eq:one-tree-limsup}
\limsup_{h\to\infty}\sup_{|s|\le S,\,f\in\mathcal F_K}e_t(h,s,f)
\le\min\left(2,\frac{K(\Gamma+3)A_S^2}{24}\lambda^{2L}W_L(t)\right).
\end{equation}

To average over \(T_L\), write \(\tau_L(d)=\TV(\mathcal L_d(T_L),\mathcal L_{d_*}(T_L))\). By the fixed-generation continuity proved in Section~\ref{sec:moments}, \(\sup_{|s|\le S}\tau_L(d_h(s))\to0\). In the joint expectation with any \(|g|\le1\) of the first \(L_0\) generations, change the \(T_L\) law to its law at \(d_*\) at a cost of at most \(2\tau_L(d_h(s))\). The remaining difference is bounded by the mean of \(e_t(h,s,f)\) under this law. Put the suprema over \(s\) and \(f\) inside this mean before taking a limsup. The summands on the countable set of shapes are bounded by 2, so the reverse Fatou inequality and \eqref{eq:one-tree-limsup} bound the limsup of the joint difference by
\[
\frac{K(\Gamma+3)A_S^2}{24}\lambda^{2L}\E W_L
=\frac{K(\Gamma+3)A_S^2}{24}\lambda^{2L}.
\]
Here the Gaussian variance in the target expectation is \(A(s)W_L(T^*)\).

To pass from \(W_L\) to \(W\), couple them on \(T^*\) and use \eqref{eq:gaussian-cont}. The error is at most \(\sqrt{A_S}(\E|W_L-W|)^{1/2}\), which tends to zero by \eqref{eq:population}. We may now let \(L\to\infty\), having taken the limsup in \(h\) for each fixed \(L\). This proves \eqref{eq:joint-result} uniformly for tests in \(\mathcal F_K\) at each fixed \(K\). For arbitrary \(f\in\BL\), replace it in both expectations by \(f_\eta\), paying at most \(2\eta\). Use the preceding result with \(K=\sqrt6\,\eta^{-3}\), then let \(\eta\downarrow0\). This proves \eqref{eq:joint-result} with both test-function suprema.

\subsection{Proof of the accuracy and fourth-moment limits}

Write \(U_h=\sqrt h\,\MH\), \(U=\sqrt{A(s)W}\,G\). By \eqref{eq:scalar-result}, \(\E[U_h^2]\) is bounded uniformly for \(|s|\le S\) and all sufficiently large \(h\). Also \(\E[U^2]=A(s)\). For \(R\ge1\), the test \(\min(|z|,R)/R\) lies in \(\BL\). The discarded tail of the absolute first moment is bounded by the second moment divided by \(R\), for both \(U_h\) and \(U\). Taking \(h\to\infty\) by \eqref{eq:joint-result} and then \(R\to\infty\) proves uniform convergence of the absolute first moment. Since \(\E|U|=\sqrt{2A(s)/\pi}\,\E\sqrt W\), this is \eqref{eq:accuracy-result}.

The upper bound in \eqref{eq:fourth-result} follows from \eqref{eq:scalar-result} and \eqref{eq:kurt-upper}. For the lower bound, apply \eqref{eq:joint-result} to the bounded Lipschitz truncation \(\min(z^4,R)\), rescaled to lie in \(\BL\). It gives \(\E[U_h^4]\ge \E\min(U^4,R)-o(1)\), uniformly for \(|s|\le S\) at fixed \(R\). The difference \(\E[U^4]-\E\min(U^4,R)\) is bounded by \(\E[(A_S^2 W^2G^4-R)_+]\), which vanishes as \(R\to\infty\) by \eqref{eq:population}. Finally \(\E[U^4]=3A(s)^2\E[W^2]\), proving the limit.

\subsection{Bounds and an integral for the accuracy prefactor}

The identity \(\E W=1\) and H\"older's inequality give
\[
1\le(\E\sqrt W)^{2/3}(\E[W^2])^{1/3}.
\]
Applying Cauchy--Schwarz to \(\sqrt W\) and the indicator of \(W>0\) gives the upper bound in
\begin{equation}\label{eq:sqrt-w-bounds}
\left(\frac{1-\lambda^2}{1+\lambda^2}\right)^{1/2}
 \le \E\sqrt W
 \le \sqrt{\PP(W>0)}
 \le \sqrt{1-e^{-d_*}}<1 .
\end{equation}
Thus the Gaussian with variance \(A(s)\) has a larger absolute first moment than the variance mixture with the same variance, and the limiting accuracy uses the absolute moment of the mixture.

For \(p_0=1/100\), the parameters in \eqref{eq:parameters} give
\[
\lambda=-8/25,\qquad d_*=625/128,\qquad |c|=2151/3200,\qquad b=625/64 .
\]
Then \(A(0)=3200/2151\), \(\E[W^2]=689/561\) and \(K_*=689/187\). In this case the rigorous bounds are \(\sqrt{561/689}\le\E\sqrt W\le\sqrt{1-e^{-625/128}}\), so \(0.9023\le \E\sqrt W\le0.9963\). For instance, the lower decimal follows by squaring and the upper follows from \(e^{625/128}<135\), obtained by summing the exponential series through degree 18 and bounding the remainder by a geometric series.

The Laplace transform \(\varphi(t)=\E e^{-tW}\) obeys \(\varphi(bt)=\exp(d_*(\varphi(t)^2-1))\), by the branching identity for \(W\). The absolute-moment constant also has the integral representation
\begin{equation}\label{eq:sqrt-w-integral}
\E\sqrt W=\frac{1}{2\sqrt\pi}\int_0^\infty (1-\varphi(t))\,t^{-3/2}\,dt .
\end{equation}
This follows from the integral for \(\sqrt w\) obtained by integration by parts for \(w>0\) and then Tonelli's theorem. The same identity holds at \(w=0\), so the integral and the bounds both use the unconditioned law of \(W\).

%% file: sec5-tree-conditional.tex
\section{Conditioning on the full unmarked tree}\label{sec:conditional}

Given a full unmarked shape, the messages at the cut remain independent under the product reference law, but their variances depend on the subtrees below them. The main step is to control the fluctuations of the subtree capacities. This gives a common variance estimate for the Gaussian approximation.

\subsection{The second moment over shapes}

For any particular depth-\(j\) tree \(\tau\), let \(N_\tau\) be its root channel, \(X_j(\tau)=\E[M_j^2\mid T_j=\tau]\), and \(Y_j(\tau)=\E[M_j^4\mid T_j=\tau]\). The identities of Section~\ref{sec:moments} apply tree by tree. At each clause the two child BMS channels can differ, since the gauge uses each child's own output involution. The product over clauses is now at a fixed count. Write
\[
\zeta_j(d)=\E_d[X_j(T_j)^2],\qquad
\E_d X_j(T_j)=x_j(d),\qquad \zeta_j(d)\le \E_d Y_j(T_j)=y_j(d).
\]
The inequality is conditional Jensen's inequality.

\begin{lemma}[Capacity fluctuations over shapes]\label{lem:shape-variance}
Under \eqref{eq:hypotheses}, for every \(S>0\),
\begin{equation}\label{eq:shape-variance}
\limsup_{h\to\infty}\sup_{|s|\le S}
\frac{\zeta_h(d_h(s))}{x_h(d_h(s))^2}\le\frac{1+\lambda^2}{1-\lambda^2}.
\end{equation}
\end{lemma}

\begin{proof}
For two child channels with independent squared reliabilities \(u,v\), the capacity of their clause is the mean of
\[
C(u,v)=\frac{\lambda^2(u+v)+\kappa'uv}{1-\lambda^2uv}
\]
by \cite[Lemma~3.3]{PeiKS}. This formula applies to different child channels because it is an identity at fixed reliability values. From \cite[Lemma~3.4(ii)]{PeiKS}, \(C(u,v)\le\lambda^2(u+v)+(\kappa'+2C_x)uv\) on \([0,1]^2\). The capacity of a \(\star\)-product of BMS channels is at most the sum of their capacities \cite[Lemma~3.5(i)]{PeiKS}. Thus, writing \(B=\kappa'+2C_x\), we have the pointwise tree estimate
\[
X_{j+1}\le \sum_{e=1}^{N}\bigl(\lambda^2(X_e+X'_e)+BX_eX'_e\bigr).
\]
Here \(N\) is the root clause count and \(X_e,X'_e\) are the two child capacities at depth \(j\). Under the law of the shape all those child capacities are i.i.d., independent of \(N\sim\Pois(d)\).

Let \(a_e=\lambda^2(X_e+X'_e)+BX_eX'_e\), with \(x=x_j(d)\), \(\zeta=\zeta_j(d)\). Independence gives
\[
\E a_e=2\lambda^2x+Bx^2,\qquad
\E[a_e^2]=\lambda^4(2\zeta+2x^2)+4\lambda^2 Bx\zeta+B^2\zeta^2.
\]
The square of the random sum has expectation \(d\,\E[a_e^2]+d^2(\E a_e)^2\). Hence
\begin{equation}\label{eq:zeta}
\begin{split}
\zeta_{j+1}\le{}&\kappa\lambda^2\zeta_j+(\kappa\lambda^2+\kappa^2)x_j^2
 +2\kappa Bx_j\zeta_j+dB^2\zeta_j^2\\
&+2\kappa d Bx_j^3+d^2B^2x_j^4.
\end{split}
\end{equation}
For \(d=d_h(s)\) and \(j\ge j_1\), \(\zeta_j\le\Gamma x_j^2\), so the last four terms are \(O(x_j^3)\) uniformly in \(j,h,s\) for \(|s|\le S\) and large \(h\). Divide by \(x_{j+1}^2\ge\kappa^2 x_j^2(1-\kappa x_j)^2\). With \(x_j\to0\) in the sense of \eqref{eq:decay} and \(\kappa\to1\), the resulting inequality for \(\zeta_j/x_j^2\) has limiting slope \(\lambda^2\) and intercept \(1+\lambda^2\). For any small \(\eta>0\), both are bounded by their limits plus \(\eta\) uniformly from some fixed depth \(J\) and for large \(h\). Iterate from \(\zeta_J/x_J^2\le\Gamma\), take \(h\to\infty\), and let \(\eta\downarrow0\) to obtain \eqref{eq:shape-variance}.
\end{proof}

For each \(L\ge1\) and fixed depth-\(L\) shape \(t\), we also have
\begin{equation}\label{eq:prefix-second}
\sup_{|s|\le S}\left|\E_{d_h(s)}[h M_h^2\mid T_L=t]-A(s)W_L(t)\right|
\longrightarrow0 .
\end{equation}
To prove this, compare \(U_h=\sqrt h\,M_h\) conditional on \(T_L=t\) with \(V_h=\sqrt h\,\lambda^L\sum_{v\in\partial t}\xi_v\) under the reference law of Section~\ref{sec:block}. Denote the reference moments by \(x=x_{h-L}(d_h(s))\), \(y=y_{h-L}(d_h(s))\). Independence and symmetry give
\[
\E[V_h^2]=h x W_L(t),\qquad
\E[V_h^4]=h^2\lambda^{4L}\bigl(Zy+3Z(Z-1)x^2\bigr).
\]
For fixed \(t,L\), \eqref{eq:shift-depth} gives the desired limit for \(\E[V_h^2]\) and bounds \(\E[V_h^4]\) uniformly. The fourth moment of \(U_h\) given \(t\) is at most
\(h^2y_h(d_h(s))/\PP_{d_h(s)}(T_L=t)\). The numerator is uniformly bounded by the fourth-moment estimate and \eqref{eq:scalar-result}, while the denominator tends uniformly to \(\PP_{d_*}(T_L=t)>0\). Apply Lemma~\ref{lem:compare} to \(\min(z^2,R)/(2R)\in\BL\) for \(R\ge1\). For fixed \(R\) the error tends to zero uniformly in \(|s|\le S\), since \(x=O(h^{-1})\) and \(Z\) is fixed. Each discarded second-moment tail is bounded by the respective fourth moment divided by \(R\). Taking \(h\to\infty\) and then \(R\to\infty\) proves \eqref{eq:prefix-second}.

We can now prove \eqref{eq:conditional-second}. Fix \(L\) and abbreviate \(d=d_h(s)\), \(A=A(s)\), \(W_L=W_L(T_h)\). Expanding the square gives
\begin{equation}\label{eq:cond-square}
\E_d[(hX_h-AW_L)^2]
=h^2\zeta_h(d)-2A\,\E_d[hM_h^2 W_L]+A^2\E_d[W_L^2] .
\end{equation}
By Lemma~\ref{lem:shape-variance} and the scalar limit, the first term is bounded by \(A^2\E[W^2]+o(1)\), uniformly in \(|s|\le S\). For the middle expectation, restrict to any finite set of shapes of \(T_L\). By \eqref{eq:prefix-second} and fixed-generation continuity, the restricted sum tends uniformly to \(A\) times the restricted second moment of \(W_L(T^*)\). The summands are nonnegative. Increasing the finite set to include all shapes, and using \(\E[W_L(T^*)^2]<\infty\) and boundedness of \(A\), gives
\[
\liminf_{h\to\infty}\inf_{|s|\le S}
 \left(\E_d[hM_h^2 W_L]-A\,\E[W_L(T^*)^2]\right)\ge0 .
\]
Finally \(\E_d[Z_L^2]\) is a polynomial in \(d\) at fixed \(L\): conditioning on the previous generation gives \(\E_d[Z_{k+1}^2]=(2d)^2\E_d[Z_k^2]+4d\,\E_d Z_k\) and \(\E_d Z_k=(2d)^k\). Thus the last term of \eqref{eq:cond-square} approaches \(A^2\E[W_L(T^*)^2]\) uniformly. Substitution in \eqref{eq:cond-square} gives a limsup bounded by \(A_S^2(\E[W^2]-\E[W_L(T^*)^2])\), which equals the right side of \eqref{eq:conditional-second} by \eqref{eq:population}.

\subsection{Gaussian approximation and accuracy}

Fix integers \(1\le L'<L\), \(K<\infty\), and \(f\in\mathcal F_K\). Condition on \(T_h\), and let \(t=T_{L'}\), \(Z=Z_{L'}(t)\). Below each \(v\in\partial t\), the depth-\((h-L')\) subtree has fixed shape \(\tau_v\). Write \(X_v=X_{h-L'}(\tau_v)\), \(Y_v=Y_{h-L'}(\tau_v)\), and abbreviate \(x=x_{h-L'}(d_h(s))\), \(y=y_{h-L'}(d_h(s))\). Under the product reference law given \(T_h\), let \(\xi_v\) be the independent symmetric scores from those subtrees. Their second and fourth moments are \(X_v,Y_v\).

Apply Lemma~\ref{lem:compare} with \(\omega=\sqrt h\). Conditional on \(t\) alone, the subtrees have independent shapes with \(\E X_v=x\) and \(\E\sqrt{X_v}\le\sqrt{x}\). By independence and concavity of \(u\mapsto\min(2,u)\), the expected bound in \eqref{eq:compare} given \(t\) is at most
\[
\min\left(2,(1+\sqrt x)^Z-1+(8+5\sqrt h)Z^2x\right).
\]
It tends to zero for fixed \(t,L'\) uniformly in \(s\) by \eqref{eq:shift-depth}. Fixed-generation total variation continuity and bounded convergence on the countable shape space then give convergence to zero after averaging over \(t\), still uniformly in \(|s|\le S\).

Next apply \eqref{eq:replacement} with \(\omega=\sqrt h\,\lambda^{L'}\) and set \(V=h\lambda^{2L'}\sum_v X_v\). The Gaussian replacement error for \(\gamma_f(V)\), averaged over \(T_h\), is at most
\begin{equation}\label{eq:cond-replacement}
\frac{K h^2 \lambda^{4L'}}{24}(2d)^{L'}(y+3\zeta_{h-L'}(d))
 \le \frac{K\Gamma}{6}\lambda^{2L'}\kappa^{L'}(hx)^2 .
\end{equation}
Here \(\E Z=(2d)^{L'}\), \(\zeta_{h-L'}\le y\le\Gamma x^2\) for large \(h\), and \(d=d_h(s)\). The \(\limsup_h\sup_{|s|\le S}\) of this bound is at most \((K\Gamma/6)A_S^2\lambda^{2L'}\).

The variance \(V\) is compared with \(A(s)W_L(T_h)\) by partitioning the generation-\(L\) population among the subtrees. If \(\tau\) is one independent depth-\((h-L')\) shape with degree \(d_h(s)\), then
\begin{align*}
V-A(s)W_L(T_h)
 &=\lambda^{2L'}\sum_{v\in\partial t}
     \bigl[hX_{h-L'}(\tau_v)-A(s)W_{L-L'}(\tau_v)\bigr],\\
\E|V-A(s)W_L(T_h)|
 &\le \kappa^{L'}\bigl(\E\bigl[|hX_{h-L'}(\tau)-A(s)W_{L-L'}(\tau)|^2\bigr]\bigr)^{1/2}.
\end{align*}
Apply \eqref{eq:conditional-second} at \(n=h-L'\) with \(s'=sn/h\), so \(d_n(s')=d_h(s)\) and \(|s'|\le S\). For \(W'=W_{L-L'}(\tau)\), the expression inside the norm is
\[
hX_n-A(s)W'=\frac{h}{n}\bigl(nX_n-A(s')W'\bigr)
+\left(\frac{h}{n}A(s')-A(s)\right)W'.
\]
The second term tends to zero in \(L^2\) uniformly in \(s\), since the tree moment \(\E[(W')^2]\) is bounded for fixed \(L,L'\) and \(A\) is uniformly continuous there. Since \(\kappa^{L'}\to1\), we obtain
\[
\limsup_{h\to\infty}\sup_{|s|\le S}\E |V-A(s)W_L(T_h)|
\le A_S \left(\frac{2}{b-1}\right)^{1/2}|\lambda|^{L-L'} .
\]
By \eqref{eq:gaussian-cont} the limsup of the averaged Gaussian test error from this variance change is at most the square root of the right side.

The comparison error, \eqref{eq:cond-replacement} and the variance change prove that the inner limsup in \eqref{eq:conditional-law}, for \(f\in\mathcal F_K\), is bounded by
\[
\frac{K\Gamma A_S^2}{6}\lambda^{2L'}+
 \sqrt{A_S}\left(\frac{2}{b-1}\right)^{1/4}|\lambda|^{(L-L')/2}.
\]
Taking \(L'=\lfloor L/2\rfloor\) and then \(L\to\infty\) makes both terms vanish. Smoothing gives \eqref{eq:conditional-law} for \(f\in\BL\) at an error of at most \(2\eta\) using \(f_\eta\), followed by \(\eta\downarrow0\). In particular the estimate takes \(h\to\infty\) before \(L\to\infty\), and its expectation is over the tree in the depth-\(h\) experiment.

For \eqref{eq:conditional-acc}, apply \eqref{eq:conditional-law} to \(\min(|z|,R)/R\) for fixed \(R\ge1\). With \(v=A(s)W_L(T_h)\), the two averaged first-moment tails are bounded by \(h\,\E[(\MH)^2]/R\) and \(\E v/R\), respectively. The former is uniformly bounded times \(1/R\) by \eqref{eq:scalar-result}, and the latter is \(A(s)\kappa^L/R\), with \(\kappa^L\to1\) uniformly for fixed \(L\). Taking the limsup in \(h\), then \(L\to\infty\), and finally \(R\to\infty\), removes the truncation. Use the first absolute moment \(\sqrt{2v/\pi}\) of the Gaussian and the factor \(1/2\) in Bayes accuracy to obtain \eqref{eq:conditional-acc}.

%% file: psat-window.bbl
\begin{thebibliography}{9}

\bibitem{Barthel}
W.~Barthel, A.~K. Hartmann, M.~Leone, F.~Ricci-Tersenghi, M.~Weigt, and R.~Zecchina.
\newblock Hiding solutions in random satisfiability problems: a statistical mechanics approach.
\newblock \emph{Phys. Rev. Lett.}, 88(18):188701, 2002.
\newblock \href{https://doi.org/10.1103/PhysRevLett.88.188701}{doi:10.1103/PhysRevLett.88.188701}.
\newblock \href{https://arxiv.org/abs/cond-mat/0111153v2}{arXiv:cond-mat/0111153v2}.

\bibitem{Gu}
Y.~Gu.
\newblock Exact reconstruction thresholds on hypertrees over a symmetric binary alphabet.
\newblock Preprint, 2026.
\newblock \href{https://arxiv.org/abs/2606.21699v1}{arXiv:2606.21699v1}.

\bibitem{GuPandey}
Y.~Gu and A.~Pandey.
\newblock Community detection in the hypergraph stochastic block model and reconstruction on hypertrees.
\newblock \emph{Proceedings of the 37th Conference on Learning Theory}, PMLR 247, 2024.
\newblock \href{https://proceedings.mlr.press/v247/gu24a.html}{Proceedings article}.
\newblock \href{https://arxiv.org/abs/2402.06856v2}{arXiv:2402.06856v2}.

\bibitem{GRP}
Y.~Gu, H.~Roozbehani, and Y.~Polyanskiy.
\newblock Broadcasting on trees near criticality.
\newblock Preprint, 2020.
\newblock \href{https://arxiv.org/abs/2005.07801v1}{arXiv:2005.07801v1}.

\bibitem{Jain}
V.~Jain, F.~Koehler, J.~Liu, and E.~Mossel.
\newblock Accuracy-memory tradeoffs and phase transitions in belief propagation.
\newblock \emph{Proceedings of the 32nd Conference on Learning Theory}, PMLR 99, 2019.
\newblock \href{https://proceedings.mlr.press/v99/jain19b.html}{Proceedings article}.
\newblock \href{https://arxiv.org/abs/1905.10031}{arXiv:1905.10031}.

\bibitem{PeiKS}
Y.~R. Pei.
\newblock Log-concavity and Kesten--Stigum tightness for planted 3-SAT broadcasts.
\newblock Zenodo preprint, 2026.
\newblock \href{https://doi.org/10.5281/zenodo.24023169}{doi:10.5281/zenodo.24023169}.

\bibitem{RSZ}
F.~Ricci-Tersenghi, G.~Semerjian, and L.~Zdeborov\'a.
\newblock Typology of phase transitions in Bayesian inference problems.
\newblock \emph{Phys. Rev. E}, 99(4):042109, 2019.
\newblock \href{https://doi.org/10.1103/PhysRevE.99.042109}{doi:10.1103/PhysRevE.99.042109}.
\newblock \href{https://arxiv.org/abs/1806.11013v2}{arXiv:1806.11013v2}.

\end{thebibliography}
